\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={A near-resolvable design on 65 points and eleven further cases for block size 16},pdfauthor={Christopher Nelson}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\BF}{\mathrm{BF}}
\title{\textbf{A near-resolvable design on $65$ points and eleven further cases for block size $16$}}
\author{Christopher Nelson\\
\small Multitude Observatory --- Multipass AI LLC\\
\small ORCID \href{https://orcid.org/0009-0008-1359-2574}{0009-0008-1359-2574}}
\date{30 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We construct a simple near-resolvable $2$-$(65,16,15)$ design and a uniform base factorisation $\mathrm{BF}_{15}(16,64)$ made of cosets of subspaces of $\mathbb{F}_2^6$. Together they give simple near-resolvable $2$-$(64q+1,16,15)$ designs, which we build and check in full for $q=17$, $23$, $27$, $31$, $37$, $41$, $47$, $53$, $59$, $79$ and $97$. This settles twelve entries of Abel's Table 9 for $v=16t+1$: $t=4$ and $t=4q$ for these eleven $q$. A program rebuilds and verifies every design.
\end{abstract}

\section{The result}

A \emph{near-resolvable} $2$-$(v,16,15)$ design consists of rounds of blocks of size $16$ on a set of $v$ points. Each round partitions all but one point, and each pair of distinct points occurs in exactly $15$ blocks, counting multiplicity. This is the $(v,16,15)$ NRB of Abel~\cite[p.~25]{abel}. Each point belongs to $15(v-1)/15=v-1$ blocks. Thus there are $v(v-1)/16$ blocks, hence $v$ rounds, and each point misses exactly one round. A design is \emph{simple} if all its blocks are distinct.

We also use Abel's definition of a base factorisation \cite[Section~3]{abel}. A \emph{uniform} $\BF_{15}(16,64)$ is a collection of partitions (classes) of a $64$-set, each into blocks of size $8$ only or into blocks of size $16$ only, such that each point lies in exactly $15$ blocks of size $8$, and for each pair of distinct points the number of blocks of size $16$ containing it plus twice the number of blocks of size $8$ containing it equals $15$.

\begin{theorem}\label{main}
\begin{itemize}
\item[(a)] There is a simple near-resolvable $2$-$(65,16,15)$ design.
\item[(b)] There is a uniform $\BF_{15}(16,64)$ with $64$ classes, no two of which share a block.
\item[(c)] For each $q\in\{17,23,27,31,37,41,47,53,59,79,97\}$ there is a simple near-resolvable $2$-$(64q+1,16,15)$ design.
\end{itemize}
\end{theorem}

Abel~\cite[Lemma 8.10 and Table 9]{abel} proved existence at $v=16t+1$ for every positive $t$ outside a table of $149$ values. One of them, $t=2$, is known not to exist \cite[Lemma 8.1]{abel}; the other $148$ were left open. Theorem~\ref{main} covers the following twelve entries of that table.
\begin{center}
\small
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}lrrrrrrrrrrrr@{}}\toprule
$t$ & 4 & 68 & 92 & 108 & 124 & 148 & 164 & 188 & 212 & 236 & 316 & 388\\
$v$ & 65 & 1089 & 1473 & 1729 & 1985 & 2369 & 2625 & 3009 & 3393 & 3777 & 5057 & 6209\\
$q$ & --- & 17 & 23 & 27 & 31 & 37 & 41 & 47 & 53 & 59 & 79 & 97\\\bottomrule
\end{tabular}
\end{center}

The method is Abel's Theorem~3.6 with Lemma~2.3 \cite{abel}: a uniform $\BF_{15}(16,g)$ gives partial rounds on $q$ groups of size $g$ for every odd prime power $q>16$, each missing one group, and a near-resolvable design on $g+1$ points completes them. Abel applies this with $g=16$ for $t=q$ \cite[Lemma~8.3]{abel} and observes that $g=32$ gives nothing, because no $(33,16,15)$ NRB exists \cite[Remark~3.7]{abel}. For $g=64$, Abel lists the design on $65$ points as the case $t=4$ of Table~9 and does not give the required base factorisation: the base factorisations of \cite[Section~3]{abel} have $k$ or $2k$ points. Parts (a) and (b) supply the two ingredients. The case $g=128$ is the subject of the companion paper~\cite{n129}, which gives a cyclic $(129,16,15)$ NRB and a uniform $\BF_{15}(16,128)$ and so covers the entries $t=8$, $136$, $152$, $184$, $232$ and $376$ of Table~9. None of them is among the twelve above, and neither paper uses the other.

\begin{remark}\label{scope}
By \cite[Theorem~3.6]{abel}, parts (a) and (b) imply that a $(64q+1,16,15)$ NRB exists for every odd prime power $q>16$. Sections~\ref{frame} and~\ref{fill} give the construction for every such $q$ and show in addition that the designs are simple. Part (c) lists only the eleven values of $q$ for which $t=4q$ is in Table~9 and for which we expanded the design and counted every pair. One further entry of the table, $t=284$ with $q=71$, has the same form; we did not expand it and it is not part of (c).
\end{remark}

\section{The design on 65 points}\label{small}

Let $G=\Z_8\times\Z_8$ and write the element $(x,y)$ as the integer $8x+y$. The points are the $64$ elements of $G$ and one more point $\infty$. Let $H=2G$, the subgroup of the sixteen elements with $x$ and $y$ both even. Take the four blocks
\begin{center}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}r|*{16}{r}@{}}\toprule
$S_1$ & 10 & 15 & 21 & 26 & 29 & 30 & 34 & 42 & 43 & 49 & 50 & 51 & 52 & 55 & 61 & $\infty$\\
$S_2$ & 4 & 11 & 14 & 18 & 24 & 31 & 38 & 39 & 40 & 41 & 53 & 54 & 56 & 57 & 59 & 63\\
$S_3$ & 3 & 5 & 7 & 8 & 12 & 13 & 16 & 19 & 22 & 25 & 36 & 44 & 46 & 48 & 60 & 62\\
$S_4$ & 1 & 2 & 6 & 9 & 17 & 20 & 23 & 27 & 28 & 32 & 33 & 35 & 37 & 45 & 47 & 58\\
\bottomrule
\end{tabular}
\end{center}
For each $g\in G$ the round missing $g$ consists of $S_1+g,\ldots,S_4+g$, where $\infty+g=\infty$. The round missing $\infty$ consists of the four cosets of $H$ in $G$.

\begin{lemma}\label{base}
These $65$ rounds form a simple near-resolvable $2$-$(65,16,15)$ design.
\end{lemma}
\begin{proof}
The table contains $\infty$ and each integer from $1$ to $63$ once, so the round for $g$ partitions all points except $g$. The cosets of $H$ partition $G$.

For $d\in G\setminus\{0\}$ let $N(d)$ be the number of ordered pairs $(a,b)$ of elements of $G$ in a common row with $a-b=d$. Two points $u\ne u'$ of $G$ lie together in $S_i+g$ exactly when $(u-g,u'-g)$ is such a pair in row $i$, and each pair $(a,b)$ with $a-b=u-u'$ arises from the single translation $g=u-a$. So $u,u'$ lie together in $N(u-u')$ translated blocks. A direct count over the table gives
\[
   N(d)=14\ \text{ for } d\in H\setminus\{0\},\qquad N(d)=15\ \text{ for } d\notin H .
\]
As a control, the table has $3\cdot120+105=465$ pairs of elements of $G$, hence $930$ ordered pairs, and $15\cdot14+48\cdot15=930$. Two points of $G$ lie in a common coset of $H$ exactly when their difference is in $H$, so the last round adds one to the first count. A point $u\in G$ lies with $\infty$ in $S_1+g$ exactly when $u-g$ is one of the fifteen finite entries of $S_1$. Hence every pair occurs $15$ times.

Simplicity is a finite statement about the $260$ blocks. The program of Section~\ref{repro} sorts them and finds them distinct.
\end{proof}

The count of $N$ and the comparison of the $260$ blocks rest on computation alone; both take a few lines to repeat.

\paragraph{How the rows were found.} The map $(x,y)\mapsto(-y,x-y)$ has order three on $G$, fixes $H$ and splits the nonzero elements into $21$ triples, five of them inside $H$. The first row consists of $\infty$ and five whole triples, and the map carries the second row to the third and the third to the fourth, each of these rows having one element of every remaining triple. For an element $d$ of order two the ordered pairs counted by $N(d)$ come in pairs $(a,b),(b,a)$, so $N(d)$ is even and cannot be $15$; this is why the last round uses a subgroup containing the three such elements. A short randomised search over rows of this shape found the table. Only the displayed table is needed for verification.

\section{A base factorisation from subspaces}\label{factor}

Let $V=\F_2^6$ with the usual dot product, and write a vector as the integer $0,\ldots,63$ with the same binary digits. For a subspace $U$ of $V$ let $U^\perp=\{x\in V: u\cdot x=0\text{ for all }u\in U\}$. The cosets of $U^\perp$ partition $V$ into blocks of size $64/|U|$: blocks of size $8$ if $\dim U=3$ and of size $16$ if $\dim U=2$. Call this partition the \emph{class} of $U$.

\begin{lemma}\label{weights}
Let $\mathcal U$ be a list of $64$ subspaces of $V$, each of dimension $2$ or $3$, such that every nonzero vector of $V$ lies in exactly four of them. Then the classes of the members of $\mathcal U$ form a uniform $\BF_{15}(16,64)$.
\end{lemma}
\begin{proof}
Let $a$ members have dimension $3$ and $b$ dimension $2$. Counting members and nonzero vectors gives $a+b=64$ and $7a+3b=4\cdot63$, so $a=15$ and $b=49$. Each class is a partition into blocks of one size, and each point lies in one block of each of the $15$ classes with blocks of size $8$.

Let $x\ne y$ and $d=x+y$. The points $x,y$ lie in a common block of the class of $U$ exactly when $d\in U^\perp$. Counting a block of size $8$ twice, the class of $U$ therefore gives the pair the weight $(|U|/4)\,[d\in U^\perp]$. For a fixed $d$ the map $u\mapsto(-1)^{u\cdot d}$ is a character of $U$, trivial exactly when $d\in U^\perp$, so
\[
   \frac{|U|}{4}\,[d\in U^\perp]=\frac14\sum_{u\in U}(-1)^{u\cdot d}.
\]
Sum over $\mathcal U$. The zero vector occurs $64$ times and each nonzero $u$ four times, and $\sum_{u\ne0}(-1)^{u\cdot d}=-1$ because $d\ne0$. The total weight is $\tfrac14(64-4)=15$.
\end{proof}

So it suffices to cover the nonzero vectors four times. We use four partitions of $V\setminus\{0\}$ into subspaces without their zero.

Let $F=\F_2[X]/(X^3+X+1)$, a field with eight elements since the cubic has no root in $\F_2$. Write its elements as the integers $0,\ldots,7$, with the coefficient of $X^i$ as binary digit $i$, and identify $(x,y)\in F^2$ with the vector $8x+y$ of $V$. Let
\begin{gather*}
   \Gamma_a=\{(x,ax):x\in F\}\ \ (a\in F),\qquad \Gamma_\infty=\{(0,x):x\in F\},\\
   \Lambda_x=\{0,(x,0),(0,x),(x,x)\}\ \ (x\in F\setminus\{0\}).
\end{gather*}
The nine subspaces $\Gamma_a,\Gamma_\infty$ have dimension $3$ and meet pairwise only in $0$, so they partition the nonzero vectors. The seven subspaces $\Lambda_x$ have dimension $2$ and partition the nonzero vectors of $\Gamma_0\cup\Gamma_\infty\cup\Gamma_1$.

Next split the six binary digits of a vector into three consecutive pairs and read each pair as an element of the field $\F_4=\{0,1,\omega,\omega^2\}$, written $0,1,2,3$. This identifies $V$ with $\F_4^3$ compatibly with addition, and multiplication by $\omega$ is the $\F_2$-linear map that sends $1,2,3$ to $2,3,1$ in each pair. The $21$ sets $\{0,z,\omega z,\omega^2z\}$ with $z\ne0$ are subspaces of dimension $2$ over $\F_2$ and partition the nonzero vectors.

Finally let $M_1$ and $M_2$ be the $\F_2$-linear maps of $V$ that send the basis vectors $1,2,4,8,16,32$ to
\[
   M_1:\ 58,\ 60,\ 3,\ 13,\ 46,\ 34,\qquad\qquad M_2:\ 51,\ 27,\ 17,\ 25,\ 46,\ 11 .
\]
Both are invertible. The list $\mathcal U$ consists of
\begin{itemize}
\item $\Gamma_a$ for the six $a\ne0,1$, and $\Lambda_x$ for the seven $x\ne0$;
\item $M_1\Gamma_a$ for the eight $a\in F$, and $M_1\Gamma_\infty$;
\item the $21$ subspaces $\{0,z,\omega z,\omega^2z\}$;
\item the images of these $21$ subspaces under $M_2$.
\end{itemize}

\begin{lemma}\label{bf}
The classes of these $64$ subspaces form a uniform $\BF_{15}(16,64)$. The $64$ subspaces are distinct, and no two classes share a block.
\end{lemma}
\begin{proof}
Each of the four items is a partition of the nonzero vectors into subspaces without zero, the second and fourth because $M_1$ and $M_2$ are invertible. There are $13+9+21+21=64$ subspaces, so Lemma~\ref{weights} applies. That $M_1,M_2$ are invertible and that the $64$ subspaces are distinct are finite checks, done by the program; the two maps were chosen for this purpose. Distinct subspaces have distinct annihilators, and a coset determines its subgroup as the set of its differences, so blocks of different classes differ.
\end{proof}

In what follows, number the classes $0,\ldots,63$ in the order of the list above, with $a$ and $x$ increasing in the first two items and the $21$ subspaces of the third item in order of their least nonzero vector, kept in the fourth. Inside a class, list the elements $x_1<x_2<\cdots$ of each block in increasing order.

\section{From the base factorisation to partial rounds}\label{frame}

Let $K=\F_q$ with $q>16$ an odd prime power. Let $R$ be a set of representatives of $K\setminus\{0\}$ up to sign. Fix distinct $c_1,\ldots,c_{16}\in K\setminus\{0\}$ and distinct $r_1,\ldots,r_8\in R$, so that $\pm r_1,\ldots,\pm r_8$ are sixteen distinct nonzero elements. The points are the pairs $(y,x)$ with $y\in K$ and $x\in V$, and the $64$ points with $y=C$ form the group $G_C$.

For each $C\in K$ and each class of Lemma~\ref{bf} define a partial round as follows.
\begin{itemize}
\item If the class has blocks of size $16$: for each of its blocks $\{x_1,\ldots,x_{16}\}$ and each $t\in K\setminus\{0\}$ take the block $\{(C+c_it,\,x_i):1\le i\le16\}$.
\item If the class has blocks of size $8$: for each of its blocks $\{x_1,\ldots,x_8\}$ and each $t\in R$ take the block $\{(C+r_it,\,x_i),\,(C-r_it,\,x_i):1\le i\le8\}$.
\end{itemize}

\begin{lemma}\label{fr}
For each $C$ these are $64$ partial rounds, each partitioning the complement of $G_C$ into $4(q-1)$ blocks of size $16$. Across all $C$, each block meets sixteen different groups, each pair of points from different groups occurs in exactly $15$ blocks, and no block repeats.
\end{lemma}
\begin{proof}
In each block the sixteen coefficients $c_i$, or $\pm r_i$, are distinct and nonzero and $t\ne0$, so the sixteen group coordinates are distinct and differ from $C$. Fix a class and a label $x\in V$. It lies in one block of the class, at one position $i$. In the first case $C+c_it$ runs once through $K\setminus\{C\}$ as $t$ runs through $K\setminus\{0\}$. In the second case $C\pm r_it$ does so as $t$ runs through $R$. So the partial round contains each point outside $G_C$ exactly once, in $64(q-1)/16$ blocks.

\emph{Pairs.} Let $(y,x)$ and $(y',x')$ have $y\ne y'$. If they occupy positions with coefficients $c\ne c'$ of a common block, then
\[
     t=(y'-y)/(c'-c),\qquad C=y-ct ,
\]
and $t\ne0$. Suppose first $x\ne x'$. For each block of size $16$ of the base factorisation containing $x,x'$ the coefficients are determined, so there is exactly one frame block through the two points. For each block of size $8$ containing $x,x'$ there are four choices of signs. Each gives one pair $(t,C)$, and reversing both signs replaces $t$ by $-t$, so exactly two of the four have $t\in R$. The number of blocks through the two points is the weight of $\{x,x'\}$, which is $15$ by Lemma~\ref{bf}. Now suppose $x=x'$. A block from a class with blocks of size $16$ contains each label once, so it contributes nothing. In each of the fifteen classes with blocks of size $8$ the label lies in one block, and the two ways of giving the points the coefficients $r_i,-r_i$ yield $t$ and $-t$, of which one is in $R$. Again the count is $15$.

\emph{Distinctness.} The labels of a frame block form a block of the base factorisation, each label once or each twice. By Lemma~\ref{bf} this identifies the class and the block in it. If the labels occur once, two positions determine $t$ and $C$ by the equations above. If they occur twice, the two group coordinates at the label $x_1$ are $C\pm r_1t$; since $q$ is odd their mean is $C$, and their difference determines $\pm t$, of which only one lies in $R$. So a frame block determines all its parameters.
\end{proof}

In the terminology of \cite[p.~25]{abel} these partial rounds form a $(16,15)$-frame of type $64^q$. The construction is the one behind \cite[Theorem~3.6]{abel}; we have written it out to fix every choice and to obtain distinct blocks.

\section{Completing the rounds}\label{fill}
\begin{proof}[Proof of Theorem~\ref{main}]
Lemma~\ref{base} is part (a) and Lemma~\ref{bf} is part (b). For (c) let $q$ be any odd prime power greater than $16$ and adjoin one point $\infty$ to the points of Section~\ref{frame}. For each $C\in K$ put a copy of the design of Section~\ref{small} on $G_C\cup\{\infty\}$, sending $g\in G$ to $(C,g)$, where the integer $g$ is read as a vector of $V$, and $\infty$ to $\infty$. For $j=0,\ldots,63$ unite the partial round for $C$ and class $j$ with the round of this copy that misses $(C,j)$. The result is a round missing exactly $(C,j)$. The rounds of the copies that miss $\infty$ together form one more round. This is the filling of \cite[Lemma~2.3]{abel} with $e=1$.

Each pair of points in different groups occurs only in the frame, and $15$ times there by Lemma~\ref{fr}. Every other pair lies in exactly one copy and occurs $15$ times in it. A block of a copy has at least fifteen points in one group, whereas a frame block meets a group at most once, and two copies share only the point $\infty$. So simplicity follows from Lemmas~\ref{base} and~\ref{fr}. For the eleven values of $q$ in (c) the program has also built the design and counted every pair and every block.
\end{proof}

\section{Reproduction and scope}\label{repro}
Run the following commands from the accompanying \texttt{anc} directory.
\begin{verbatim}
python nrb65.py
python nrb65.py 17 23 27 31 37 41 47 53 59 79 97
\end{verbatim}
The first needs only Python 3.10 or later. It computes $N(d)$ for all $d$, builds the $65$ rounds and checks that each is a partition of all points but one, that each point is missed once, that all $2080$ pairs occur $15$ times and that the $260$ blocks are distinct. It then builds the $64$ subspaces, checks that $M_1,M_2$ are invertible, that each of the four families partitions the nonzero vectors into subspaces and that the $64$ subspaces are distinct, and tests the classes against the definition: $64$ classes, $15$ with blocks of size $8$ and $49$ with blocks of size $16$, every point in $15$ blocks of size $8$, and weight $15$ for each of the $2016$ pairs. It prints two \texttt{PASS} lines and \texttt{ALL OK}. A check that fails stops the program with an error. No check relies on Python's \texttt{assert} statement, so the option \texttt{-O} switches none of them off.

The second command needs NumPy and adds a full expansion for each $q$, with one further \texttt{PASS} line each. It uses the following choices. For prime $q$ the field is $\Z_q$; for $q=27$ it is $\F_3[X]/(X^3-X-1)$ with the element $c_0+c_1X+c_2X^2$ numbered $c_0+3c_1+9c_2$, and the program tests the field axioms exhaustively. $R$ consists of the smaller number in each pair $\pm t$, the $c_i$ are the elements numbered $1,\ldots,16$ and the $r_i$ are the first eight elements of $R$. The point $(y,x)$ has number $64y+x$ and $\infty$ has number $64q$. The program checks the frame first (each partial round misses one whole group and holds every other point once, $64$ partial rounds per group, no pair inside a group, every other pair $15$ times) and then the completed design (each round a partition of all points but one, round $i$ missing point $i$, every pair $15$ times, all blocks distinct). Add \verb|--export DIR| to save the rounds. The counts are
\begin{center}
\small
\begin{tabular}{rrrrrr}
$t$ & $q$ & $v$ & blocks/round & distinct blocks & pairs of multiplicity $15$\\\hline
$4$ & --- & $65$ & $4$ & $260$ & $2{,}080$\\
$68$ & $17$ & $1089$ & $68$ & $74{,}052$ & $592{,}416$\\
$92$ & $23$ & $1473$ & $92$ & $135{,}516$ & $1{,}084{,}128$\\
$108$ & $27$ & $1729$ & $108$ & $186{,}732$ & $1{,}493{,}856$\\
$124$ & $31$ & $1985$ & $124$ & $246{,}140$ & $1{,}969{,}120$\\
$148$ & $37$ & $2369$ & $148$ & $350{,}612$ & $2{,}804{,}896$\\
$164$ & $41$ & $2625$ & $164$ & $430{,}500$ & $3{,}444{,}000$\\
$188$ & $47$ & $3009$ & $188$ & $565{,}692$ & $4{,}525{,}536$\\
$212$ & $53$ & $3393$ & $212$ & $719{,}316$ & $5{,}754{,}528$\\
$236$ & $59$ & $3777$ & $236$ & $891{,}372$ & $7{,}130{,}976$\\
$316$ & $79$ & $5057$ & $316$ & $1{,}598{,}012$ & $12{,}784{,}096$\\
$388$ & $97$ & $6209$ & $388$ & $2{,}409{,}092$ & $19{,}272{,}736$
\end{tabular}
\end{center}
The program uses storage quadratic in $v$ and accepts $q=27$ and odd primes $16<q<512$. As a further test of the general construction it also passes for $q=19$ and $q=29$, where $t=76$ and $t=116$ are not in Table~9.

\paragraph{What is not shown.} The expansions and the counts cover only the twelve orders above and the two test cases. The entry $t=284$ of Table~9 falls under the general statement of Remark~\ref{scope}, but it was not expanded and is not among the twelve cases counted here. The count $N$ and the distinctness of the $260$ blocks in Lemma~\ref{base}, the invertibility of $M_1,M_2$ and the distinctness of the $64$ subspaces in Lemma~\ref{bf} rest on computation. We do not classify these designs, their automorphism groups or their block intersections. The frame construction here assumes that $q>16$ is an odd prime power. Odd characteristic lets us use opposite coefficients and recover $C$ by taking a mean. The proof has not been formalised.

We use Abel's account of the earlier literature on frames and base factorisations and make no novelty claim for the frame method. We found no earlier construction of a $(65,16,15)$ NRB, of a $\BF_{15}(16,64)$ or of the eleven larger designs in searches on 29 and 30 December 2026 of arXiv, Hexagon, the works that OpenAlex lists as citing \cite{abel}, and the web. The only construction they turned up for block size $16$ at an entry of Table~9 is the companion paper \cite{n129}, which concerns other orders. The other results were a general review of resolvable and near-resolvable designs and papers on other block sizes or other kinds of design. We could not search MathSciNet, zbMATH or Google Scholar, and we claim no priority.

\section*{How this work was made}
In Multitude, OpenAI GPT-6.3 Astra found the design on $65$ points and the base factorisation, wrote the first proof and expanded the twelve designs. Anthropic Claude Fable 5.2 rebuilt all twelve designs from the written description with a separate program, counted every pair and block again, read the proof, and wrote this paper and the accompanying program. GPT-6.3 Astra then read the paper, ran the program again and asked for corrections to the account of the scope, which Claude Fable 5.2 made. Christopher Nelson set up the system and authorised it to deposit papers that pass its checks. Christopher Nelson has not checked the mathematics. These are checks by models. No human referee has reviewed the work.

\end{document}